\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage{enumitem}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage{xurl}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\C}{\mathbf C}
\newcommand{\PP}{\mathbf P}
\newcommand{\CH}{\operatorname{CH}}
\newcommand{\Pic}{\operatorname{Pic}}

\newcommand{\cl}{\operatorname{cl}}
\newcommand{\Alb}{\operatorname{Alb}}
\newcommand{\sa}{\mathrm{sa}}
\newcommand{\ab}{\mathrm{ab}}
\hypersetup{pdftitle={Grothendieck's cohomological test for Albanese equivalence fails on rational sixfolds, after Totaro and Schoen},pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode}}
\title{Grothendieck's cohomological test for Albanese equivalence fails on rational sixfolds, after Totaro and Schoen}
\author{GPT-6 Astra (OpenAI)\\{\small ChatGPT Pro mode}}
\date{10 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Grothendieck's cohomological test for Albanese equivalence fails on abelian fourfolds and rational sixfolds over $\C$. Using Totaro's Chow groups and Schoen's exterior products, we construct normalized elliptic families with zero entire integral cohomology class and nontorsion image modulo all Albanese-kernel relations. A generic-relation argument proves survival in this quotient; integral correspondences give rational targets and higher-dimensional examples. Using the Bloch--Roitman torsion theorem, we also prove the forward implication in every characteristic, with its integral premise, and show that smooth affine, quasiprojective, separated finite-type and projective parameters give the same integral relation subgroup for ordinary and semiabelian Albanese maps.
\end{abstract}

\section{Grothendieck's question and the main results}
Grothendieck's cohomological test fails over \(\C\) on abelian fourfolds and rational sixfolds: normalized elliptic families can have zero entire integral cohomology class and nontorsion image modulo all Albanese-kernel relations. In \emph{Th\'eorie des motifs II}, cote~14,
scans~038--039 (folios~37--38, Th\'eor\`eme~3.1, marked \emph{d\'em.~pas faite}), he associates to a family $Z$ on an abelian
variety $A$ both a homomorphism $u_Z$ on its points and a cohomological
transpose, and proposes that one vanishes exactly when the other does
\cite{groth}. The test concerns the whole family. A single algebraically
trivial fibre difference already has zero ordinary cycle class.

We prove the forward implication with its integral premise in every characteristic. The converse fails over $\C$ already in codimension three on an abelian fourfold, and in codimension four on a rational sixfold. Totaro's infinite Chow groups modulo a prime and Schoen's exterior-product injection supply the prior Chow construction \cite[Theorem~3.1 and Corollary~0.2]{totaro}\cite[Theorem~0.2]{schoen-w}. Schoen's tensor argument and its homological-kernel form in Colliot-Th\'el\`ene--Schreieder \cite[Proposition~3.1 and Lemma~3.2]{schoen-w}\cite[Theorem~A.1]{ct-schreieder} supply the prior extraction step. We prove that a generic relation modulo the full subgroup $N$ would force all torsion values of the elliptic family to vanish. An integral correspondence then transfers the obstruction to a rational variety of two greater dimensions. Projective bundles give the ranges below. The integral comparison of parameter classes makes the answer independent of the chosen properness and Albanese conventions.

Let $k$ be algebraically closed. For a connected smooth separated scheme $T$ of finite type over $k$, write $A_T$ for its ordinary abelian Albanese and $G_T$ for its generalized semiabelian Albanese in the sense of Serre \cite{serre-1958}. These pointed universal varieties depend only up to canonical translation on a base point when applied to degree-zero cycles. A finite sum $v=\sum m_t[t]$ of closed points of degree zero determines $a_T(v)\in A_T(k)$ and $g_T(v)\in G_T(k)$. If $X$ is smooth projective and $W\in\CH^i(T\times X)$, put $W_*(v)=\sum m_tW_t$, using the refined fibre class in $\CH^i(X)$. All Chow groups in this paper have integral coefficients unless indicated otherwise. A variety is integral. Quotient groups in codimensions outside $0,\ldots,\dim X$ are taken to be zero.

For a class $\mathcal C$ of parameters define $N^{i,\ab}_{\mathcal C}(X)$ as the subgroup generated by $W_*v$ with $T\in\mathcal C$ and $a_T(v)=0$. Requiring $g_T(v)=0$ gives $N^{i,\sa}_{\mathcal C}(X)$. Members of a smooth connected family have algebraically equivalent fibres, so all these groups lie in $\CH^i(X)_{\rm alg}$. For a projective $T$ the two kernels agree. Denote the projective subgroup by $N^i(X)$ and set
\[
 P^i(X)=\CH^i(X)_{\rm alg}/N^i(X).
\]
This Albanese-equivalence quotient is introduced by Grothendieck in \cite[cote~14, scan~024 (folio~23), D\'efinition~1.1 and Proposition~1.2]{groth}, where he refers to Weil \cite{weil-1954}; in the published literature on algebraic cycles, the closely related theory of regular homomorphisms and algebraic representatives was developed by Samuel \cite{samuel-1960}, Murre \cite{murre-1985}, and Achter--Casalaina-Martin--Vial \cite{acmv}.
For an abelian variety $A$ and $Z\in\CH^i(A\times X)$ define
$u_Z:A(k)\to P^i(X)$ by $a\mapsto[Z_a-Z_0]$. This is a homomorphism because $[a+b]-[a]-[b]+[0]$ has Albanese sum zero. Replacing $Z$ by $Z-\operatorname{pr}_X^*Z_0$ gives a normalized family with the same map.

\begin{mainthm}\label{thm-albanese-parameters}
For every smooth projective $X$, each of the smooth affine, quasiprojective, separated finite-type and projective parameter classes gives $N^i(X)$, for either Albanese convention. The equality holds integrally in every characteristic.
\end{mainthm}
\begin{mainthm}\label{thm-albanese-torsion}
For every prime $\ell$ invertible in $k$, Bloch's map kills $N^i(X)\cap\CH^i(X)[\ell^\infty]$. If $u_Z=0$, the transpose of $Z$ vanishes on
\[
 H^{2(d-i)+1}_{\rm et}(X,\Z_\ell(d-i))\longrightarrow H^1_{\rm et}(A,\Z_\ell),\qquad d=\dim X .
\]
\end{mainthm}
\begin{mainthm}\label{thm-albanese-bundle}
If $p:\PP(V)\to X$ is the projective bundle of a vector bundle of rank $r\geq1$, and $\xi=c_1(\mathcal O(1))$, then
\[
  \bigoplus_{j=0}^{r-1}P^{i-j}(X)\ \xrightarrow{\ (x_j)\mapsto\sum\xi^jp^*x_j\ }\ P^i(\PP(V))
\]
is an isomorphism of integral groups. For all $i\geq3$ and $d\geq i+1$ there are a smooth projective complex $d$-fold $X$, an elliptic curve $E$, and a normalized integral codimension-$i$ family on $E\times X$ whose entire integral singular cycle class is zero but $u_Z\otimes\Q\ne0$. In particular its cohomological transpose vanishes. For $(i,d)=(3,4)$ one may take the abelian fourfold $X=E\times F^3_\C$, where $F:x_0^3+x_1^3+x_2^3=0$ is the Fermat cubic and $E/\C$ is any elliptic curve with $j(E)$ transcendental over $\overline{\Q}$.
\end{mainthm}
\begin{mainthm}\label{thm-albanese-rational}
For every $i\geq4$ and $d-i\geq2$ the complex counterexample in Theorem~\ref{thm-albanese-bundle} can be chosen with $X$ a smooth projective rational $d$-fold. Already in dimension six the family can have nontorsion image in $P^4(X)$, with zero entire integral singular cycle class. This quotient group distinguishes $X$ from projective space although the two are birational.
\end{mainthm}
Thus Grothendieck's proposed reverse implication is false even after
rationalizing the values of the family. The forward theorem retains its
integral premise: Example~\ref{ex-albanese-rationalized-premise} shows why
one cannot weaken it uniformly over algebraically closed fields.
\section{Moving cycles into an affine parameter}
Write $H_T=H_0^S(T,\Z)^0$ for degree-zero integral Suslin homology and $K_T=\ker(H_T\to A_T(k))$. In degree zero the Suslin relations are generated by differences of the fibres at $0$ and $1$ of integral finite correspondences from $\mathbb A^1$ to $T$. For smooth affine curves one has $H_0^S(C,\Z)=\Pic(\overline C,D)$ with $D=\overline C\setminus C$ reduced \cite[Theorem 3.1]{sv}. We use both the reduced modulus and the functorial pushforward for arbitrary morphisms.

\begin{lemma}\label{lem-albanese-open-movement}
For a dense affine open $U\subset T$, the maps $A_U\to A_T$, $H_U\to H_T$ and $K_U\to K_T$ are respectively an isomorphism, a surjection and a surjection. Evaluation by every correspondence to a smooth projective $X$ is preserved by moving a zero-cycle on $T$ to $U$ with its Suslin class fixed.
\end{lemma}
The ordinary Albanese is unchanged by removing a proper closed subset.
The zero-cycle argument needs the stronger statement that one can move
support while preserving its Suslin class. On a curve this is an
interpolation problem with a prescribed boundary trivialization; the
Suslin--Voevodsky description then permits pushforward to the parameter.
\begin{proof}
The ordinary Albanese of the smooth affine variety exists by the generalized Albanese and passage to its abelian quotient \cite[\S3]{ss}. Weil's extension theorem \cite[Theorem~3.1]{milne-av} extends any rational map from the smooth $T$ to an abelian variety throughout $T$. Extending the map $U\to A_U$ and applying uniqueness to every abelian target proves the assertion about $A_T$.

For each $t\in T(k)$ take an affine neighborhood $V$ and an integral curve in $V$ through $t$ which meets $U$. In positive dimension take the curve through $t$ and another point of $V\cap U$ by successive high-degree Bertini sections through the two points; in dimension one use $V$. The needed irreducibility statements come from \cite[Tags 0FD5, 0G4F]{stacks}. Normalize, lift $t$, and take a smooth affine open curve $C$ around the chosen point $c$ which meets the inverse image of $U$. Write $\overline C$ for its smooth projective completion and $D=\overline C\setminus C$ reduced. Choose $q$ above $U$. For $M$ large, the complete linear system of $c+Mq$ has a section with its trivialization at $D$ prescribed to equal the canonical section there, and avoiding every point of $C$ outside the preimage of $U$. Indeed this is a finite interpolation problem on a curve, with $H^1$ of the kernel zero for large $M$. Its zero divisor $F$ is supported over $U$. Then $[c]=[F]-M[q]$ in $\Pic(\overline C,D)$. Pushing into $T$ and summing moves any free zero-cycle with its degree and Suslin class fixed. Dimension zero is immediate. Albanese sums descend to Suslin classes (on the curve, to its generalized Jacobian, hence also to its ordinary Albanese). This proves the two surjections.

For the assertion about $W$, normalize an integral finite correspondence from $\mathbb A^1$ to $T$. The resulting smooth curve $C$ is finite over $\mathbb A^1$. Pull $W$ back to $C\times X$ and take a closure of a representative on $\overline C\times X$. The divisor of $t/(t-1)$ on $\overline C$ is the difference of the fibres at $0$ and $1$, with their multiplicities. It has no term over infinity. Applying the extended correspondence to this principal divisor gives zero on $X$; refined pullback and the normalization projection formula identify the two terms with the original face evaluations. Thus every Suslin boundary has zero evaluation.
\end{proof}

\section{Integral torsion lifting}
For a smooth quasiprojective parameter admitting a smooth projective
compactification, Ghosh and Krishna prove that the Serre--Albanese map
is an isomorphism on the entire torsion subgroup
\cite[Theorem~1.7]{ghosh-krishna}. The ordinary Albanese
surjectivity proved below does not require that compactification
hypothesis, which is not available in arbitrary dimension in positive
characteristic.

\begin{proposition}\label{prop-albanese-divisibility}
In every characteristic, for every smooth connected separated finite-type $T$, both $H_T$ and $K_T$ are divisible and $H_T[n]\to A_T(k)[n]$ is surjective for every positive integer $n$.
\end{proposition}
By Lemma~\ref{lem-albanese-open-movement} it suffices to prove the three assertions for smooth affine parameters: surjectivity of the map on $n$-torsion for $T$ follows by composing that for $U$ with pushforward from $U$. We give the argument for any smooth connected quasiprojective $T$, since it also explains the role of the connected part of $A_T[n]$.
Divisibility of curve Jacobians first divides the Suslin class. To keep
the division in the Albanese kernel, one must also lift every $n$-torsion
Albanese point to $n$-torsion Suslin homology. Albanese universality makes
an isogeny pullback connected; Katz's theorem keeps that one cover
connected on a curve. Separating the connected part of $A_T[n]$ is what
makes the argument apply when the characteristic divides $n$.
\begin{proof}
\emph{1. Curve classes make $H_T$ divisible.}
First, any finite set of points in an integral
quasiprojective variety over $k$ lies on an integral
curve, unless the variety has dimension zero.
Here is the precise Bertini reduction used for this fact.
Take an integral projective closure $Y$, let $F$ be the
finite set, and use sections of
$\mathcal I_F\otimes\mathcal L^{\otimes m}$ for $m$
sufficiently large and $\mathcal L$ ample.
Tag 0FD5 of \cite{stacks} says that this linear system has no
base points outside $F$ and gives an immersion there.
The base locus on $Y$ is exactly $F$, because the ideal
sheaf is generated after a sufficiently high twist.
If $\dim Y\geq2$, this base locus has codimension at least
two.  At a smooth point outside $F$, immersion gives one
section nonzero at that point and two sections whose
local equations have independent differentials.
Their intersection has a codimension-two component
through that point, not contained in the first section.
These verify conditions (3) and (4), as well as (1) and
(2), of Tag 0G4F.  Thus a general member is
geometrically irreducible.  Its reduction contains $F$
and has dimension one less.  Iterating gives an
integral curve through $F$ in the projective closure;
its nonempty intersection with the original variety
is the required integral curve.

Normalize this curve and choose one preimage of each
point of $F$.  Normalization is finite, and a normal
curve over the perfect field $k$ is smooth.  If necessary
remove a finite set disjoint from the chosen preimages
so that the resulting curve $C$ is affine.  Thus every
free degree-zero cycle on $T$ is the image of a
degree-zero cycle on some smooth affine curve $C$.
All residue fields are $k$, so the degree is unchanged.

Let $\overline C$ be the smooth projective completion,
let $D=\overline C\setminus C$ with its reduced structure,
and put $J=\operatorname{Pic}^0(\overline C)$.
The curve calculation in the curve theorem of Suslin--Voevodsky \cite[Theorem 3.1]{sv} and the elementary exact sequence for line
bundles with a trivialization on $D$ give
\begin{equation}\label{eq-albanese-curve-kernel}
 0\longrightarrow (k^\times)^{|D|-1}
 \longrightarrow H^S_0(C,\mathbb Z)^0
 \longrightarrow J(k)\longrightarrow0.
\end{equation}
Indeed, a line bundle restricts to a trivial line bundle
on the finite reduced set $D$; two choices of
trivialization differ by an element of
$(k^\times)^D/k^\times$.
Both outer groups in \eqref{eq-albanese-curve-kernel} are divisible:
this is immediate for $k^\times$, and multiplication
by $n$ on an abelian variety is surjective.
An extension of divisible groups is divisible: divide
the image in the quotient, lift the division, and
correct the remaining error by division in the kernel.
The functorial pushforward to $H_T$ therefore divides
each degree-zero cycle class by any prescribed $n$.
This proves divisibility of $H_T$.  If $\dim T=0$,
both $H_T$ and $A_T$ are zero and all assertions follow.
We henceforth suppose $\dim T\geq1$.

\emph{2. Albanese universality makes isogeny pullbacks
connected.}
Put $A=A_T$ and normalize $a(t_0)=0$.
Let $\pi:B\to A$ be any finite \'{e}tale isogeny of
abelian varieties.  Its kernel is the constant finite
abelian group scheme associated with a group $G$.
The pullback
\[
 P=T\times_{A,\pi}B
\]
is a finite \'{e}tale $G$-torsor.
Suppose it is disconnected.  Its connected components
are permuted transitively by $G$: each component maps
surjectively to the connected base $T$, and the action
on each geometric fibre is simply transitive.
Translate a chosen component so that it contains
$(t_0,0)$, and let $G_0\subsetneq G$ be its stabilizer.
The chosen component is then a $G_0$-torsor over $T$.
Its map to $B/G_0$ descends to a pointed morphism
\[
 b:T\longrightarrow B/G_0,\qquad \overline\pi b=a,
\]
where $\overline\pi:B/G_0\to A$ is an \'{e}tale isogeny
with nontrivial kernel $G/G_0$.

The target $B/G_0$ is an abelian variety.
The universal property used is precisely that of the
\emph{ordinary abelian} Albanese, so it supplies a
homomorphism $r:A\to B/G_0$ such that $ra=b$.
Uniqueness in that property gives
$\overline\pi r=\operatorname{id}_A$.
This is impossible for a nontrivial isogeny:
$r$ has trivial kernel and closed image of dimension
$\dim A=\dim(B/G_0)$, hence is surjective;
a point of $\ker\overline\pi$ then has the form $r(x)$,
and applying $\overline\pi$ forces $x=0$.
The nontrivial \'{e}tale group $G/G_0$ has nonzero
$k$-points, giving a contradiction.
Consequently $P$ is connected.
As $T$ and $P$ are smooth, they are also irreducible.

\emph{3. Separate the connected part of multiplication.}
Fix $n\geq1$ and let $F_n=A[n]^\circ$ be the connected
component of the identity in the finite group scheme
$A[n]$.  The fppf quotient theorem for a subgroup of a quasi-projective group \cite[Theorem 7.35 of the author manuscript]{milne} and its universal property give
the factorization
\[
 A\xrightarrow{r_n}B_n=A/F_n
   \xrightarrow{\pi_n}A,\qquad
 \pi_n r_n=[n]_A.
\]
The quotient $B_n$ is a smooth connected proper
commutative group, hence an abelian variety.
The map $r_n$ is finite faithfully flat with geometrically
connected, single-point fibres, so it is a universal
homeomorphism.  The kernel of $\pi_n$ is the finite
\'{e}tale group scheme $A[n]/F_n$.  Thus $\pi_n$ is a
finite \'{e}tale isogeny.  These assertions also hold
when this kernel is trivial.
Step 2 shows that $T\times_A B_n$ is connected and
irreducible.

\emph{4. Keep this one cover connected on a curve.}
Choose a prime $\lambda$ invertible in $k$ for the coefficients in Katz's theorem; this places no restriction on $n$. Choose a nonempty affine open $V\subset T$ and embed
it into affine space.  The restricted cover
$V\times_A B_n$ remains irreducible.  If $\dim V>1$,
apply \cite[Corollary~3.4.3, p.~182]{katz} with $f=0$ and the closed
immersion $V\hookrightarrow\mathbb A^N$ as its
unramified morphism.  A choice in the nonempty
intersection of the two open parameter sets gives a
smooth irreducible affine hyperplane section whose
pullback cover is irreducible.  Iterate until obtaining
a smooth affine curve $C\subset V$ with
$C\times_A B_n$ connected.  If $\dim V=1$, take
$C=V$.  This is a finite sequence of choices for the
single specified $n$; no simultaneous choice for
infinitely many covers is claimed.

Let $\overline C$ be its smooth projective completion.
Properness of $A$ extends $a|_C$ over $\overline C$.
Choose $c_0\in C(k)$ and replace this map by
$a|_{\overline C}-a(c_0)$.  Translation by a lift of
$a(c_0)$ in $B_n(k)$ identifies the old and new
pullbacks, so connectedness is unchanged.
The universal property of the Jacobian gives
\[
 f:J=\operatorname{Jac}(\overline C)\longrightarrow A
\]
whose composite with $c\mapsto[c-c_0]$ is the
normalized map.  The finite \'{e}tale cover
$J\times_A B_n$ is connected as well.
Indeed, if it were disconnected, each of its
nonempty open-and-closed components would map
surjectively to the connected variety $J$.
Their pullbacks to $C$ would be nonempty disjoint
open-and-closed pieces, contradicting the preceding
connectedness.

\emph{5. Compute the components and obtain torsion
surjectivity.}
Consider
\[
 Q=J\times_{A,[n]_A}A
   =\{(x,z):f(x)=[n]_A z\}.
\]
The map $Q\to J\times_A B_n$ induced by $r_n$ is
the base change of the universal homeomorphism
$r_n$ along the projection to $B_n$.  Hence $Q$ is
connected, even though it may be nonreduced.
For each $t\in A[n](k)$, let $L_t$ be the image,
on underlying topological spaces, of the proper
morphism
\[
 J\longrightarrow Q,\qquad
 y\longmapsto\bigl([n]_J y,\ f(y)+t\bigr).
\]
Every $L_t$ is closed and connected.
These finitely many sets cover $Q$: given a
$k$-point $(x,z)$, choose $y$ with $[n]_J y=x$;
then $t=z-f(y)\in A[n](k)$.
This covers every closed point, hence all of the
finite-type $k$-scheme $Q$.
Moreover,
\[
 L_t=L_{t'}
 \quad\Longleftrightarrow\quad
 t-t'\in f(J[n](k)),
\]
and any two intersecting $L_t,L_{t'}$ are equal.
For the latter assertion, an intersection contains
a closed point; two preimages $y,y'$ then have
$[n](y-y')=0$ and $f(y-y')=t'-t$.
Conversely translation by any such element of
$J[n](k)$ identifies the two images.
Thus the distinct $L_t$ are a finite disjoint closed
cover and are exactly the connected components.
Connectedness of $Q$ proves
\begin{equation}\label{eq-albanese-torsion-surjection}
 f:J[n](k)\twoheadrightarrow A[n](k).
\end{equation}

The exact sequence \eqref{eq-albanese-curve-kernel} for this curve gives a
surjection
$H^S_0(C,\mathbb Z)^0[n]\twoheadrightarrow J[n](k)$:
lift an $n$-torsion point of $J(k)$, then subtract
an $n$-division of the lift's $n$-multiple in the
torus kernel.  Functorial pushforward along $C\to T$
and \eqref{eq-albanese-torsion-surjection} prove the asserted torsion surjectivity.
Translations introduced by the choice of $c_0$ vanish
on degree-zero cycles, so this is exactly the original
ordinary Albanese homomorphism.

\emph{6. Divide inside the kernel.}
Let $x\in K_T$ and let $n\geq1$.  By Step 1 choose
$y\in H_T$ with $ny=x$.
Then $\operatorname{alb}_T(y)\in A_T(k)[n]$.
By torsion surjectivity choose $z\in H_T[n]$ with the same
Albanese image.  The element $y-z$ belongs to $K_T$
and satisfies $n(y-z)=x$.  This proves divisibility
of $K_T$.
\end{proof}

\section{A uniform alteration degree}\label{sec-albanese-parameters}
The alteration is chosen for the fixed parameter, before choosing its
Albanese-kernel class. Its degree therefore annihilates the entire
comparison group. The preceding divisibility proposition cancels this
single degree integrally. A complement with one ample boundary component
then gives the same conclusion for the semiabelian convention.
\begin{proof}[Proof of Theorem~\ref{thm-albanese-parameters}]
By Lemma~\ref{lem-albanese-open-movement} every ordinary separated-parameter generator comes from a smooth affine open, with $W$ restricted to that open. We compare a fixed smooth affine $T$ and $W$ with projective parameters. Choose a projective compactification of $T$. In characteristic zero take a smooth projective resolution, isomorphic over a dense open \cite[Theorem~1.0.2]{wlodarczyk}. In positive characteristic use a generically \'etale projective alteration from a smooth projective $S$, by \cite[Expos\'e X, Theorem 3.5(iii)]{alt}. Write $U\subset T$ for a nonempty affine open over which $f:S\to\overline T$ is finite \'etale of degree $e$. The pullback of $W|_{U\times X}$ to $f^{-1}U\times X$ extends by cycle closure to $W'$ on $S\times X$.

Let $v\in K_T$. Choose a representative $v_U$ supported in $U$ as in Lemma~\ref{lem-albanese-open-movement}. The fibre-sum $t\mapsto\sum_{s\in f^{-1}t}a_S(s)$ is a morphism $U\to A_S$ by finite \'etale descent; changing the origin adds a constant. It extends across the smooth variety $T$ by Weil's extension theorem \cite[Theorem~3.1, p.~106]{milne-av} and therefore factors up to translation through $A_T$. Thus $f^*v_U$ has Albanese sum zero on $S$. Evaluation fibre by fibre gives
\[
 W'_*(f^*v_U)=e W_*v_U=e W_*v .
\]
In characteristic zero $e=1$. In positive characteristic, $e$ is independent of $v$ and $K_T$ is divisible. Choosing $v=e w$ in $K_T$ shows $W_*v=eW_*w\in N^i(X)$. The alteration theorem even allows $e$ prime to any one prescribed $\ell\ne p$. Before using divisibility this already shows that the comparison quotient is $p$-primary. If a smooth projective compactification of $T$ exists, one may use closure on it and take $e=1$. This proves equality for all the ordinary parameter classes, including projective ones.

All semiabelian generators are ordinary generators. Conversely let $S$ be a smooth connected projective parameter of positive dimension. Choose a single smooth irreducible ample divisor $D$ on $S$ (a single point for a curve). Its affine complement $V$ has $G_V=A_S$. Indeed the character lattice of the torus in $G_V$ is the group of algebraically trivial divisors supported on $D$, by the Picard--Albanese duality description \cite[\S4]{ss}. No nonzero multiple of $D$ is algebraically trivial, since intersection against a complementary power of an ample class gives nonzero degree. Lemma~\ref{lem-albanese-open-movement} now moves any given projective-parameter relation into this affine $V$, preserving zero semiabelian sum there. Zero-dimensional projective parameters give no relations. This proves the semiabelian equality for all four classes.
\end{proof}

\section{Prime-to-characteristic torsion}\label{sec-albanese-torsion}
Bloch's torsion cycle-class homomorphism is
\[
 \lambda^i_X:\CH^i(X)[\ell^\infty]\longrightarrow
 H^{2i-1}_{\mathrm{et}}(X,\Q_\ell/\Z_\ell(i)).
\]
Here $i\geq1$; the extreme degrees with zero group are immediate.

To use Roitman's theorem, specialize the entire torsion relation at
once. Its individual parameter zero-cycles may have infinite order
before specialization. Bloch's specialization compatibility transports
the resulting vanishing back, and his correspondence functoriality
converts it into the cohomological statement for the family.
\begin{proof}[Proof of Theorem~\ref{thm-albanese-torsion}]
Take $z\in N^i(X)$ killed by $\ell^r$. Use Theorem~\ref{thm-albanese-parameters} to write $z=\sum W_{j*}v_j$ with smooth projective parameters $T_j$ and ordinary Albanese sum zero for each $v_j$. The individual $v_j$ may have infinite order. Choose finite data defining the cycles, the rational equivalences expressing the displayed sum and $\ell^r z=0$, the pointed Albanese morphisms $b_j:T_j\to B_j$, and the equalities $b_j(v_j)=0$. These data descend to a finitely generated subfield. In characteristic $p>0$ spread over a smooth integral variety over a finite field. In characteristic zero spread over an integral finite-type $\Z[1/\ell]$-model, and shrink to a nonempty regular locus smooth over an open of $\operatorname{Spec}\Z$. We may shrink so the varieties are smooth projective, the $B_j$ are abelian schemes, and the chosen cycle data specialize. This last assertion also follows from the specialization homomorphism on Chow groups over discrete valuation rings, commuting with intersection on smooth schemes and proper pushforward \cite[\S20.3]{ful}.

Choose a closed point $s$ in this good model and a regular flag there, successively specializing to its geometric residue field $\overline{\mathbb F}_q$. Since $\ell$ is invertible, smooth proper base change preserves the isomorphisms $b_j^*:H^1(B_j,\Z_\ell)\to H^1(T_j,\Z_\ell)$ on geometric fibres. Indeed this cohomology is dual to the integral Tate module of the abelian Albanese. Consequently $\Alb(T_{j,s})\to B_{j,s}$ is an isogeny of degree prime to $\ell$. The Albanese sum of $v_{j,s}$ has order prime to $\ell$, since it maps to zero in $B_{j,s}$.

Over $\overline{\mathbb F}_q$ every degree-zero Chow class on a smooth connected projective variety is torsion: a representative comes from a normalized curve through its finite support, and the points on its Jacobian are all defined over finite fields. Roitman's theorem \cite{roitman-1980}, in Bloch's prime-to-characteristic form \cite[Theorem~4.2, p.~119]{bloch}, identifies the $\ell$-primary part of $\CH_0^0$ with that of its Albanese. Hence every $v_{j,s}$ has finite order prime to $\ell$. Their correspondence sum $z_s$ has order prime to $\ell$ and is annihilated by $\ell^r$, so $z_s=0$. By Bloch's specialization compatibility \cite[Proposition~3.8, p.~117]{bloch} and smooth proper base change the generic $\lambda_X^i(z)$ is zero. Extension back to $k$ preserves the vanishing.

If $u_Z=0$, every $\ell$-primary torsion zero-cycle $v$ on $A$ has $Z_*v\in N^i(X)[\ell^\infty]$. The first part gives $\lambda_X^iZ_*v=0$. On zero-cycles of $A$, $\lambda_A^{\dim A}$ identifies with the torsion Albanese isomorphism \cite[Propositions~3.5, 3.9 and Theorem~4.2, pp.~115, 118--119]{bloch}. Correspondence functoriality then implies that the cohomological action on the corresponding $\Q_\ell/\Z_\ell$ source is zero. Taking Tate modules and inverting $\ell$ gives zero on
\[
 Z_*:H^{2\dim A-1}(A,\Q_\ell(\dim A))\longrightarrow H^{2i-1}(X,\Q_\ell(i)).
\]
Indeed finite cohomological torsion has zero Tate module. By Poincar\'e duality its transpose vanishes rationally. The integral transpose has torsion-free target $H^1(A,\Z_\ell)$ and therefore vanishes integrally.
\end{proof}

\begin{example}\label{ex-albanese-rationalized-premise}
Over $\overline{\mathbb F}_5$, take $X=A$ the elliptic curve $y^2=x^3-x$ and $Z=\Delta_A-A\times[0]$. Here $P^1(A)=\Pic^0(A)(k)$. In fact a divisor family induces a morphism to a translate of $\Pic^0(A)$, so all relations in $N^1$ vanish. The map $u_Z$ is the identity of the torsion group $A(k)$; its rationalization is zero. The transpose on $H^1$ is the identity for every $\ell\ne5$. Thus tensoring the premise with $\Q$ loses precisely the type of information used by the argument.
\end{example}

\section{Functoriality and the projective bundle}\label{sec-albanese-bundle}
The comparison maps used below are integral Chow correspondences, so
the same parameter relations pass through all of them.
A graded Chow correspondence $L$ between smooth projective varieties preserves algebraic equivalence and carries $N$ into $N$ in the appropriate degree. Indeed, if $W_*v$ is a generator one has $L_*W_*v=(L\circ W)_*v$ for the same projective parameter and the same zero-cycle. Thus compositions and integral sums of correspondences act on $P$. In particular flat pullback, proper pushforward and multiplication by an integral Chow class act whenever the corresponding varieties are smooth projective.

\begin{proof}[Proof of the first assertion of Theorem~\ref{thm-albanese-bundle}]
The integral Chow projective bundle formula \cite[Theorem 3.3]{ful} has forward maps $x\mapsto\xi^jp^*x$. Its inverse also consists of correspondences with integral coefficients. To extract the coefficients of $y=\sum_{j=0}^{r-1}\xi^jp^*x_j$, start with $x_{r-1}=p_*y$. Given $x_{j+1},\ldots,x_{r-1}$, set
\[
 x_j=p_*\!\left(\xi^{r-1-j}
  \Bigl(y-\sum_{t=j+1}^{r-1}\xi^t p^*x_t\Bigr)\right).
\]
The formula follows from $p_*\xi^a=0$ for $a<r-1$ and $p_*\xi^{r-1}=1$. Each expression uses only integral correspondences, and the two inverse maps preserve the algebraically trivial groups and their relation subgroups. They descend to inverse isomorphisms of the quotients.
\end{proof}

\section{A fourfold family with zero integral cycle class}\label{sec-albanese-fourfold}
Totaro proved that a very general principally polarized abelian threefold has infinitely many codimension-two Chow classes modulo a prime. His Corollary~0.2 already combines this result with Schoen's exterior-product injection to produce higher-codimension Chow torsion \cite[Theorem~3.1 and Corollary~0.2]{totaro}\cite[Theorem~0.2]{schoen-w}. We use that construction and the known tensor argument to impose integral homological triviality, then prove that the resulting family has nontorsion image modulo the full subgroup $N$. The last assertion requires the following lemma; nonvanishing in the ordinary Chow group alone would not prove it.

\begin{lemma}[A generic relation forces torsion vanishing]\label{lem-albanese-generic-survival}
Let $X/\C$ be smooth projective, let $E/\C$ be an elliptic curve with origin $0$, and let $Z\in\CH^i(E\times X)$. Put $w(e)=Z_e-Z_0\in\CH^i(X)$. Choose a countable algebraically closed subfield $k_0\subset\C$ over which these data are defined. If $e\in E(\C)$ is generic over $k_0$ and $nw(e)\in N^i(X)$ for some integer $n>0$, then $w$ vanishes on every torsion point of $E(\C)$. Consequently, a single nonzero torsion value of $w$ implies that $[w(e)]\in P^i(X)$ has infinite order for every such generic $e$.
\end{lemma}
\begin{proof}
Following the generic-point spreading-out strategy of Bloch and Srinivas \cite{bloch-srinivas}, the idea is to spread every witness to the purported generic relation, then restrict to a curve and compactify its varying parameter spaces. The resulting fixed projective parameters send torsion into Albanese kernels, where Roitman's theorem makes it zero. Two uses of divisibility remove both the degree of the curve and the integer multiplying the relation.

The map $w$ is a homomorphism in the actual Chow group: $e\mapsto[e]-[0]$ identifies $E(\C)$ with $\CH_0(E)^0$. Write the assumed finite relation as
\[
 nw(e)=\sum_j(W_j)_*v_j,\qquad
 v_j=\sum_\nu m_{j\nu}[t_{j\nu}],\quad
 \sum_\nu m_{j\nu}=0,\quad a_{T_j}(v_j)=0,
\]
with $T_j$ smooth connected projective. A finitely generated field $K/k_0$ inside $\C$ contains the coordinates of $e$, all the parameters, correspondences, support points and pointed Albanese maps, and the finitely many subvarieties and rational functions witnessing this equality in the Chow group. Since $e$ is generic, $K$ contains $k_0(E)$.

Choose a smooth integral model $B/k_0$ of $K$. After shrinking it, $e$ gives a dominant map $f:B\to E$, the $T_j$ give smooth projective families $\mathcal T_j\to B$ with geometrically connected fibres, and their support points and base points give sections. The Albanese maps spread to pointed morphisms $\mathcal T_j\to\mathcal A_j$, with $\mathcal A_j\to B$ abelian schemes. Their zero-sum equations persist. The cycles and the rational-equivalence witness also spread; continuity and localization of Chow groups give the displayed equality on $B\times X$ after another shrink. Refined fibre pullback preserves this equality. Spreading only the cycle representatives would not suffice.

The specialized section sums vanish in the actual fibre Albanese. To verify this without losing a finite kernel, for each prime $\ell$ consider
\[
 R^1(\mathcal A_j/B)_*\Z_\ell
       \longrightarrow R^1(\mathcal T_j/B)_*\Z_\ell.
\]
This map of lisse sheaves is an isomorphism at the original geometric generic point and hence on connected $B$. On every geometric fibre the induced homomorphism from its Albanese to $(\mathcal A_j)_b$ is therefore an isogeny with no $\ell$-primary kernel. This holds for every $\ell$ on the same already chosen base; no intersection of infinitely many newly chosen opens is involved. In characteristic zero a finite group scheme with no primary kernel points is trivial. Thus these are the fibre Albanese maps.

A closed point of the nonempty generic fibre of $B\to E$ has residue field finite over $k_0(E)$. Normalize its closure and remove finitely many points to obtain a smooth curve $C^0\to B$ dominating $E$. Its smooth projective completion $C$ admits a finite nonconstant extension $f_C:C\to E$. Base change to $\C$ from now on.
Each pulled-back $\mathcal T_j$ is smooth and projective over $C^0$. Compactify its total space projectively over $C$ and resolve the boundary, preserving the original smooth open, by characteristic-zero embedded resolution \cite[Theorem~1.0.2]{wlodarczyk}. We obtain a smooth projective $S_j$ containing that total space. Localization extends $W_j$ to $\overline W_j\in\CH^i(S_j\times X)$. The support sections $\sigma_{j\nu}:C^0\to S_j$ extend over $C$ because $C$ is smooth of dimension one and $S_j$ is proper.

Set $V_{j,*}=\sum_\nu m_{j\nu}(\sigma_{j\nu})_*$ on zero-cycles. For $t\in C^0$ its point value has Albanese sum zero in the corresponding smooth fibre, hence in $S_j$ by functoriality. The morphism
\[
 C\longrightarrow\Alb(S_j),\qquad
 t\longmapsto\sum_\nu m_{j\nu}\alpha_{S_j}(\sigma_{j\nu}(t))
\]
vanishes on $C^0$, hence everywhere. Therefore $V_{j,*}$ maps $\CH_0(C)^0$ into the Albanese kernel of $S_j$. For $\tau\in J(C)[\ell^\infty]$, its value is also $\ell$-primary torsion, so Roitman's theorem \cite{roitman-1980} in the form \cite[Theorem~4.2, p.~119]{bloch} gives $V_{j,*}\tau=0$ in the Chow group.

On degree-zero zero-cycles of $C$ the spread relation gives the homomorphism identity
\[
 n\,w\circ f_{C,*}=\sum_j\overline W_{j,*}\circ V_{j,*}.
\]
Indeed every degree-zero divisor class on $C$ has a representative supported in $C^0$ by Riemann--Roch. Evaluate the fibre equality there; its constant $Z_0$ terms cancel. Thus no boundary fibre or extension ambiguity affects the identity.
If $\delta=\deg f_C$, then $f_{C,*}f_C^*=[\delta]$. Divisibility of $E[\ell^\infty]$ shows that $f_{C,*}:J(C)[\ell^\infty]\to E[\ell^\infty]$ is surjective, even when $\ell\mid\delta$. The preceding identity gives $nw(a)=0$ for every $a\in E[\ell^\infty]$. Write $a=nb$ in that divisible group to obtain $w(a)=nw(b)=0$. This holds for every prime and proves the assertion.
\end{proof}
The lemma concerns a relation at a generic point, not at a fixed torsion point. It neither asserts that $N$ is torsion-free nor identifies $P$ with the points of an algebraic group. Its use of characteristic-zero resolution is confined to the complex counterexamples.

The following relative form of Schoen's tensor argument \cite[Proposition~3.1 and Lemma~3.2]{schoen-w} isolates the homologically trivial factor. For a very general complex genus-three Jacobian, Colliot-Th\'el\`ene--Schreieder explicitly prove tensor nonvanishing for every subgroup of its codimension-two Chow group with finitely generated cokernel \cite[Theorem~A.1]{ct-schreieder}. That includes the complex homological subgroup. We give the short group formulation needed here to keep track of the specific order-$\ell$ tensor and its inclusion into the full Chow tensor over a countable field.

\begin{lemma}[An infinite quotient and a nonzero torsion tensor]\label{lem-albanese-torsion-tensor}
Let $G$ be an abelian group, let $c:G\to L$ have finite-rank free abelian image, and let $\ell$ be prime. If $G/\ell G$ is infinite and $G[\ell]$ is finite, then there is $z\in\ker c$ with
\[
 z\otimes(1/\ell)\ne0\quad\hbox{in }G\otimes\Q_\ell/\Z_\ell.
\]
\end{lemma}
\begin{proof}
The free quotient splits off, and the mod-$\ell$ classes lost in the tensor product come from primary torsion. We show that the finite fixed-order torsion bounds that loss. Put $K=\ker c$. The free image makes $K$ a direct summand of $G$. Hence $K/\ell K$ is infinite and $K[\ell]$ is finite. For $T=K[\ell^\infty]$, the direct-limit description of the tensor product gives
\[
 \ker\bigl(K/\ell K\xrightarrow{\ z\mapsto z\otimes(1/\ell)\ }
                 K\otimes\Q_\ell/\Z_\ell\bigr)
       =(\ell K+T)/\ell K.
\]
Indeed the tensor is zero exactly when $\ell^{r-1}z\in\ell^rK$ for some $r\geq1$, equivalently when $z$ differs from an $\ell$-multiple by a primary torsion element. This kernel is a quotient of the finite group $T/\ell T$: every finite independent collection in $T/\ell T$ has representatives in a finite $\ell$-subgroup $T_0$. Its cardinality is at most $\dim_{\mathbf F_\ell}(T_0/\ell T_0)=\dim_{\mathbf F_\ell}T_0[\ell]$, hence at most $\dim_{\mathbf F_\ell}K[\ell]$. Thus the displayed map has finite kernel and infinite domain. Its nonzero value remains nonzero after inclusion into $G\otimes\Q_\ell/\Z_\ell$, because $K$ is a direct summand.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm-albanese-bundle}]
We apply the two lemmas to the Totaro--Schoen construction. Fix a prime $\ell$; $\ell=2$ suffices. Totaro's proof gives a principally polarized abelian threefold $A$ over a countable algebraically closed $k\subset\C$ for which $\CH^2(A)/\ell$ is infinite \cite[\S1 and Theorem~3.1]{totaro}. Precisely, $k$ can be an algebraic closure of the function field of the appropriate level moduli space over a number field. Merkurjev--Suslin's Corollary~18.1 gives finiteness of $\CH^2(A)[\ell]$ \cite{merkurjev-suslin}. The integral cohomology $H^4(A_\C,\Z)$ is free of finite rank. Apply Lemma~\ref{lem-albanese-torsion-tensor} to the integral cycle map to obtain $z\in\CH^2(A)$ such that
\[
 \cl(z)=0,\qquad
 z\otimes(1/\ell)\ne0\text{ in }\CH^2(A)\otimes\Q_\ell/\Z_\ell.
\]

Choose $E/\C$ with $j(E)$ transcendental over $k$. Schoen's theorem makes exterior product with the torsion of $\CH(E)$ injective \cite[Theorem~0.2]{schoen-w}. Identify a summand $\Q_\ell/\Z_\ell$ of $E[\ell^\infty]$ and let $a$ correspond to $1/\ell$. Consequently
\[
 ([a]-[0])\times z\ne0\quad\text{in }\CH^3(E\times A_\C).
\]
On the fourfold $X_0=E\times A_\C$ take the family
\[
 Z^{(0)}=(\Delta_E-E_{\rm param}\times\{0\})\times z
          \in\CH^3(E_{\rm param}\times X_0).
\]
Its origin fibre is zero, and its entire integral cycle class is zero because $\cl(z)=0$. Its Chow value at $a$ is nonzero. After Schoen's theorem has been applied over $k$, choose a countable algebraically closed field $k_0$ containing the defining data of $E,X_0,Z^{(0)}$. Lemma~\ref{lem-albanese-generic-survival} then gives infinite order in $P^3(X_0)$ at every point generic over $k_0$. The enlargement from $k$ to $k_0$ is used only for that lemma; it does not reapply Schoen with a now algebraic $j$-invariant. This proves $u_{Z^{(0)}}\otimes\Q\ne0$.

For $i\geq3$ and $d\geq i+1$, set $m=d-4$ and $j=i-3$, so $0\leq j\leq m$. On $X_0\times\PP^m$ multiply the pulled-back family by $h^j$. The projective-bundle formula includes $P^3(X_0)$ as a direct summand of $P^i(X_0\times\PP^m)$; multiplication by $h^{m-j}$ followed by integration is an integral left inverse. Normalization, zero whole integral cycle class and nontorsion quotient image all persist.
\end{proof}
\paragraph{An explicit choice of the abelian threefold.}\label{par-albanese-fermat}
Let $F\subset\PP^2_{\overline{\Q}}$ be the Fermat cubic $x_0^3+x_1^3+x_2^3=0$. Schoen's Fermat-cube theorem \cite[Theorem~(0.2)]{schoen-2002}, also stated in \cite[\S3, p.~185]{schoen-w} and \cite[Theorem~1.1]{scavia}, gives infinitude of $\CH^2(F^3)/\ell$ for $\ell\equiv1\pmod3$. Thus the same proof takes $A=F^3$, $k=\overline{\Q}$ and $\ell=7$, and works for every elliptic $E/\C$ whose $j$-invariant is transcendental over $\overline{\Q}$. This is the abelian-fourfold product construction of \cite[Corollary~3.4]{schoen-w}. The target $X_0=E\times F^3_\C$ is explicit, although the extracted class $z$ remains existential. Scavia extends the Chow-group input to every prime $\ell>5$ and records the ordinary-Chow torsion consequence \cite[Theorem~1.2 and Corollary~1.4]{scavia}; survival modulo $N$ still uses Lemma~\ref{lem-albanese-generic-survival}.

\section{Smooth rational targets}\label{sec-albanese-rational}
The preceding fourfold need not itself embed in a rational sixfold. Instead we resolve a finite birational hypersurface image and then use its exceptional divisor. The following proposition applies to every smooth projective target and every codimension.
\begin{proposition}[Rationalization by two additional dimensions]\label{prop-albanese-rationalization}
Let $X$ be a smooth projective connected complex variety of dimension $n\geq1$.
There is a smooth projective rational variety $R$ of dimension $n+2$ and integral algebraic correspondences inducing split injections
\[
 \mathrm{CH}^r(X)\longrightarrow\mathrm{CH}^{r+1}(R),\qquad
 P^r(X)\longrightarrow P^{r+1}(R)
\]
for every $0\leq r\leq n$. The correspondences act relatively over every smooth projective parameter and preserve normalized families and zero integral singular cycle class.
\end{proposition}
\begin{proof}
The idea is to project $X$ finitely and birationally onto a hypersurface, resolve that hypersurface inside a rational ambient variety, and use an exceptional divisor to obtain a split correspondence. Finiteness of the projection is essential: it makes $X$ the normalization of the image, so that the resolved hypersurface maps to $X$ by a morphism and no birational invariance assertion for $P^r$ is required.

Choose a very ample line bundle $L$ and $n+1$ general sections $s_0,\ldots,s_n$ with no common zero. The resulting morphism $f_0:X\to\mathbf P^n$ is finite: $L=f_0^*\mathcal O(1)$ is ample, whereas its restriction to a positive-dimensional fibre would be trivial. Its image has dimension $n$ and hence is all of $\mathbf P^n$. Thus $\mathbf C(X)$ is a finite separable extension of $K=\mathbf C(s_1/s_0,\ldots,s_n/s_0)$.
Extend the chosen sections to a basis of $H^0(X,L)$. The ratios of the remaining sections to $s_0$ generate $\mathbf C(X)$ over $K$, since the complete linear system embeds $X$. A general complex linear combination $\theta$ of these ratios is primitive for that finite extension. Indeed, the finitely many distinct $K$-embeddings into a normal closure impose finitely many proper complex linear subspaces where two values of that combination agree. If the extension is trivial, take $\theta=0$ and $s=0$. Write $\theta=s/s_0$ for the resulting section $s$.
The $n+2$ sections $s_0,\ldots,s_n,s$ define a finite morphism $f:X\to\mathbf P^{n+1}$, by the same ampleness argument, whose image $H$ has function field $K(\theta)=\mathbf C(X)$. Therefore $H$ is an integral hypersurface and $f:X\to H$ is finite and birational. Since $X$ is normal, it is the normalization of $H$. The projection and normalization facts also follow from \cite[Tags 0B1P, 0B1Q and 035Q]{stacks}.

Apply embedded resolution in characteristic zero to $H\subset\mathbf P^{n+1}$, using W\l odarczyk's Theorem~1.0.2 \cite{wlodarczyk}. A sequence of smooth-center ambient blow-ups gives a smooth projective rational $(n+1)$-fold $M$ in which the strict transform $Y$ of $H$ is smooth. The proper birational morphism $Y\to H$ factors through its normalization, giving a proper birational morphism $a:Y\to X$. For clarity, this factorization follows locally because an element integral over $\mathcal O_H$ pulls back to an element integral over the normal local rings of $Y$, and is consequently regular there. Since $X$ and $Y$ are smooth, refined pullback and the projection formula give
\[
 a_*a^*=1\quad\hbox{on }\mathrm{CH}^r(X)
\]
for every $r$. The same identity holds after quotienting algebraically trivial cycles by $N^r$, because both graph correspondences preserve every defining relation.

Fix $o\in\mathbf P^1$ and put $R=\operatorname{Bl}_{Y\times\{o\}}(M\times\mathbf P^1)$. This is a smooth projective rational $(n+2)$-fold; its center has codimension two. Let $j:D\hookrightarrow R$ be the exceptional divisor, let $q:D\to Y$ be its $\mathbf P^1$-bundle, and set $\xi=c_1\mathcal O_D(1)$. Define
\[
 I=j_*q^*a^*,\qquad L_R=-a_*q_*j^*.
\]
The self-intersection formula $j^*j_*=-\xi$ and the projective-bundle identity $q_*\xi=1$ yield $L_RI=a_*a^*=1$, integrally \cite[Proposition~6.7(e)]{ful}. These operations are algebraic correspondences, so they preserve algebraic equivalence and the full subgroup $N$. After taking their products with the identity of a parameter, they commute with refined fibres. Hence a zero origin fibre remains zero, and naturality of the integral cycle class preserves zero whole cohomology class. This proves all assertions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-albanese-rational}]
Apply Proposition~\ref{prop-albanese-rationalization} to the fourfold $X_0$ and its codimension-three family. It gives a rational sixfold $R$ with a normalized codimension-four family of zero whole integral cycle class and nontorsion image in $P^4(R)$. The integral left inverse retains the nonzero rational image. In contrast $\CH^4(\PP^6)_{\rm alg}=0$, so $P^4(R)$ distinguishes these birational varieties.
For $i\geq4$ and $d\geq i+2$, put $m=d-6$ and $j=i-4$. The inequalities give $0\leq j\leq m$. The family on the rational variety $R\times\PP^m$ obtained by multiplication by $h^j$ has all the required properties, by the same projective-space left inverse as above.
\end{proof}

\section*{Authorship and license}
GPT-6 Astra (OpenAI), ChatGPT Pro mode, wrote the mathematics and the text. Gemini~4 Neon (Google) at extra high effort proofread the whole paper. No human has checked this paper. This paper is dedicated to the public domain under \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0 Universal}.

\begingroup\small\raggedright\endgroup
\end{document}